\documentclass[reqno]{amsart}

\usepackage{etoolbox}
\usepackage[dvipsnames]{xcolor}
\usepackage[
  papersize={6.5in,9.45in},
  hmarginratio={1:1},
  scale={0.8,0.9},
  includeheadfoot
]{geometry}
\usepackage{setspace}
\usepackage{mathtools}

\usepackage{stmaryrd}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\DeclareSymbolFont{notediameter}{U}{wasy}{m}{n}
\DeclareMathSymbol{\noteemptyset}{\mathord}{notediameter}{31}
\DeclareFontEncoding{LS1}{}{}
\DeclareFontSubstitution{LS1}{stix}{m}{n}
\DeclareSymbolFont{notesymbols}{LS1}{stix}{m}{n}
\DeclareSymbolFont{notesymbolstwo}{LS1}{stixfrak}{m}{n}
\DeclareMathSymbol{\notecircle}{\mathbin}{notesymbols}{"D5}
\DeclareMathSymbol{\notesetminus}{\mathbin}{notesymbolstwo}{"E4}
\DeclareMathSymbol{\notedivslash}{\mathord}{notesymbols}{"B1}
\let\dfn\emph
\AfterEndPreamble{%
  \let\phi\varphi%
  \let\epsilon\varepsilon%
  \let\geq\geqslant%
  \let\emptyset\noteemptyset%
  \let\setminus\notesetminus%
}

\newcommand{\defeq}{\coloneqq}
\providecommand{\coloneq}{\coloneqq}
\newcommand{\blank}{\mathord{-}}
\NewDocumentCommand\pair{O{\blank, \blank}}{\langle#1\rangle}

\newcommand{\tb}{\textup{b}}
\newcommand{\te}{\textup{e}}

\newcommand{\uL}{\mathrm{L}}
\newcommand{\uR}{\mathrm{R}}

\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\CC}{\mathbb{C}}

\newcommand{\cD}{\mathcal{D}}

\newcommand{\pp}{\mathfrak{p}}
\newcommand{\qq}{\mathfrak{q}}

\newcommand{\id}{\textup{id}}
\newcommand{\op}{\textup{op}}
\newcommand{\opp}[1]{{#1}^{\op}}

\DeclareMathOperator{\Min}{Min}

\DeclareMathOperator{\im}{im}
\let\lim\relax
\DeclareMathOperator*{\lim}{lim}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\gHom}{\underline{Hom}}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\gExt}{\underline{Ext}}

\DeclareMathOperator{\HH}{H}
\DeclareMathOperator{\RgHom}{\uR\underline{Hom}}
\newcommand{\Lotimes}{\otimes^{\uL}}

\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\pdim}{pd}
\DeclareMathOperator{\idim}{id}
\DeclareMathOperator{\gldim}{gld}

\DeclareMathOperator{\hdet}{hdet}

\DeclareMathOperator{\GrOp}{Gr}
\newcommand{\Gr}[1]{\GrOp(#1)}
\DeclareMathOperator{\grOp}{gr}
\newcommand{\gr}[1]{\grOp(#1)}

\newcommand{\DbGr}[1]{\cD^{\tb}(\Gr{#1})}

\makeatletter
\newcommand{\raisemath}[1]{\mathpalette{\raisem@th{#1}}}
\newcommand{\raisem@th}[3]{\raisebox{#1}{$#2#3$}}
\makeatother

\newcommand\myprintbibliography{%
    \begingroup
    \singlespacing
    \small
    \sloppy\hbadness 10000\relax
    \bibliographystyle{amsalpha}
    \bibliography{refs}
    \endgroup
}

\usepackage{tikz-cd}
\usetikzlibrary{nfold}
\tikzcdset{
  arrow style=Latin Modern,
  diagrams={>={Straight Barb[scale=0.8]}}
}
\tikzset{
  no line/.style={draw=none,
    commutative diagrams/every label/.append style={/tikz/auto=false}},
  from/.style args={#1 to #2}{to path={(#1)--(#2)\tikztonodes}}}

\usepackage{enumitem}
\setlist{nosep}
\setlist{leftmargin=0pt,labelwidth=0pt,
  labelsep=\fontdimen2\font,itemindent=!,align=left}
\setlist[1]{labelindent=\parindent}
\setlist[enumerate,1]{label=(\arabic*)}
\setlist[2]{labelindent=2\parindent}
\setlist[enumerate,2]{label=(\roman*)}

\usepackage{varioref}
\usepackage[draft=false]{hyperref}
\usepackage{orcidlink}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}
\usepackage{crossreftools}

\crefname{enumi}{}{}
\crefname{diagram}{diagram}{diagrams}
\crefname{equation}{}{}
\AtBeginDocument{\let\ref\relax\let\ref\Cref}
\makeatletter
\newcommand{\enumilabel}[2]{%
    \phantomsection
    #1\protected@edef\cref@currentlabel{[enumi][][]#1}\label[enumi]{#2}%
}
\makeatother

\usepackage{booktabs}
\usepackage{makecell}
\usepackage{multirow}
\usepackage{caption}
\makeatletter
\numberwithin{table}{section}
\AtEndPreamble{\renewcommand\c@table\c@theorem}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\newtheorem{proposition}[theorem]{Proposition}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\newtheorem{corollary}[theorem]{Corollary}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\newtheorem{example}[theorem]{Example}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\numberwithin{equation}{section}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}

\title{Prime decomposition of generalized Artin--Schelter regular algebras}

\author{Silu Liu}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, Shanghai 200240, China}
\email{liusilu@sjtu.edu.cn}

\begin{document}

\begin{abstract}
    We establish a prime decomposition theorem for noetherian generalized Artin–Schelter regular algebras. We also investigate its consequences for smash products and the Auslander theorem.
\end{abstract}


\maketitle

\section{Main results}

A more elaborate introduction would provide a detailed account of the background of the questions considered here. In the interest of keeping this note brief, the author allows herself the luxury of omitting such a discussion and proceeds directly to the main results. 

The key result of this note is based on the following, which had been established independently by Sciandra \cite{Sci26} earlier; see \cref{prop:split-mono} for a more general statement.

\begin{proposition}(\cref{cor:split-mono})\label{prop:main}
    Let $A$ be a noetherian generalized AS Gorenstein algebra, $I$ be a nonzero graded ideal of $A$. Let $I'$ be the unique graded ideal of $A$ such that $\omega_A I'=I\omega_A$, where $\omega_A$ is the balanced dualizing module of $A$. Suppose $A/I$ is a perfect $A$-module. Then the quotient map $A\to A/I'$ induces a split monomorphism
    \[\RgHom_A(A/I,A)\to \RgHom_A(A/I,A/I')\]
    in $\cD(A,A/I)$. Hence, for every $i\geqslant 0$, the induced morphism
    \[\Ext_A^i(A/I,A)\to \Ext_A^i(A/I,A/I')\]
    is a split monomorphism of graded $A$-bimodules.
\end{proposition}

The preceding result has several applications.

\begin{theorem}(\cref{thm:prime-decomposition}, \cref{cor:prime-decomposition})
    Let $A$ be a noetherian generalized AS Gorenstein algebra. Then the following are equivalent:
    \begin{enumerate}
        \item $A$ is a finite direct product of prime graded algebras;
        \item for every minimal prime ideal $\pp$ of $A$, $A/\pp$ is a projective $A$-module;
        \item for every minimal prime ideal $\pp$ of $A$, $A/\pp$ is a perfect $A$-module;
    \end{enumerate}
    In particular, every noetherian generalized AS regular algebra of dimension $d$ is a finite direct product of prime generalized AS regular algebras of dimension $d$.
\end{theorem}

\begin{proposition}(\cref{prop:primeness-of-smash-product})
    Let $A$ be a noetherian AS regular algebra. Let $H$ be a finite dimensional semisimple Hopf algebra. Suppose that $H$ acts inner faithfully and homogeneously over $A$. Then $A\# H$ is a prime ring.
\end{proposition}

The following had also appeared in \cite{Sci26}.

\begin{theorem}(\cref{thm:Auslander-thm})
    Let $A$ be a noetherian AS regular algebra. Let $H$ be a finite dimensional semisimple Hopf algebra that acts inner faithfully and homogeneously over $A$. If the $H$-action on $A$ has trivial homological determinant, then Auslander map is a bijection.
\end{theorem}

\subsection*{AI Statement and Acknowledgment}

This note was inspired by conversations with Xu-Yang Chen \orcidlink{0009-0008-5946-9555}(\href{mailto:xuyangchen21@m.fudan.edu.cn} {\nolinkurl{xuyangchen21@m.fudan.edu.cn}}), who recognized that the techniques developed in \cite{CL26} had the potential to address problems concerning the Auslander map. Most of the results were initially obtained using GPT-6.2 Astra in his interactions with the model. During the preparation of this note, GPT-6.3 Astra provided a new observation that fundamentally changed the approach and scope of the note (see \cref{prop:split-mono}). The author subsequently learned that some of these results had already been established independently by Sciandra \cite{Sci26} recently. Nevertheless, the author decided to complete and share this note, as it contains some complementary results and offers a different perspective on the problems under consideration. The author takes full responsibility for the mathematical content of this note.

\section{Preliminaries}

Throughout this note, $k$ is a field with no further assumptions. All $A$-modules are right modules unless otherwise stated, and left $A$-modules are identified with $\opp A$-modules. Noetherian rings and algebras refer to rings and algebras that are both left and right noetherian.

An \dfn{$\NN$-graded $k$-algebra} is a $\ZZ$-graded $k$-algebra $A=\bigoplus_{i\in \ZZ} A_i$ where $A_i=0$ for all $i<0$. An $\NN$-graded $k$-algebra $A$ is \dfn{locally finite} if $\dim_k(A_i)<\infty$ for all $i$, and is \dfn{connected} if $A_0=k$.

For graded $A$-modules $M$ and $N$, a graded $A$-module morphism $f: M\to N$ is \dfn{of degree $d$} if $f(M_i)\subseteq N_{i+d}$. The category of graded $A$-modules with morphisms of degree $0$ is denoted by $\Gr A$, and $\gr A$ is the full subcategory of $\Gr A$ consisting of finitely generated graded $A$-modules.

For a graded $A$-module $M$, $M(n)$ is the $n$-th \dfn{shift module} of $M$ with $M(n)_i=M_{n+i}$. For $M$, $N\in\Gr A$,
\[\gHom_A(M,N):=\bigoplus_{n\in \ZZ}\Hom_{\Gr A}(M,N(n)).\]

For convenience, following \cite{RR22} and \cite{LW25}, we drop the requirement on Gelfand--Kirillov (GK) dimensions. For noetherian connected graded Artin--Schelter regular algebras, the requirement on GK-dimension is automatically satisfied \cite[Theorem 0.3]{SZ97}.

\begin{definition}
    Let $A$ be a connected graded $k$-algebra. Then $A$ is called an \dfn{Artin--Schelter (AS) Gorenstein algebra of dimension $d$ with parameter $\ell$} if 
    \begin{enumerate}
        \item $A$ has finite self injective dimension $d$;
        \item $\gExt_A^i(k,A)\cong
            \begin{cases}
                0,\quad &i\neq d;\\
                k(\ell),\quad &i=d.
            \end{cases}$
    \end{enumerate}
    If moreover $\gldim A=d$ then $A$ is called an \dfn{Artin--Schelter regular algebra}.
\end{definition}

The concept was later extended to $\NN$-graded algebras that are not connected.

\begin{definition}\label{def:GAS-reg}
    Let $A$ be a locally finite graded $k$-algebra and let $S=A/J$, where $J$ is the graded Jacobson radical of $A$. Then $A$ is called a \dfn{generalized Artin--Schelter (AS) Gorenstein algebra of dimension $d$} if 
    \begin{enumerate}
        \item $A$ has finite self injective dimension $d$;
        \item there is an invertible graded $S$-bimodule $U$ such that, as $S$-bimodules,
        \[\gExt_A^i(S,A)\cong
            \begin{cases}
                0, &i\neq d;\\
                U, &i=d.
            \end{cases}\]  
    \end{enumerate}
    If moreover $\gldim A=d$ then $A$ is called a \dfn{generalized Artin--Schelter regular algebra}.
\end{definition}

For a $k$-algebra $A$, let $\DbGr A$ be the bounded derived category of graded $A$-modules, and let $A^{\te}$ be the enveloping algebra of $A$. 

\begin{definition}
    Let $A$ be a noetherian $k$-algebra. A complex $\Omega_A \in\DbGr {A^e}$ is called a \dfn{dualizing complex} over $A$ if
    \begin{enumerate}
        \item $\Omega_A$ has finite injective dimension on both sides;
        \item each cohomology module $\HH^i(\Omega_A)$ is finitely generated on both sides;
        \item the canonical morphisms
        \[A\longrightarrow \RgHom_A(\Omega_A,\Omega_A)\]
        and
        \[A\longrightarrow \RgHom_{\opp A}
        (\Omega_A,\Omega_A)\]
        are isomorphisms in $\DbGr{A^{\te}}$.
    \end{enumerate}
\end{definition}

Let $A$ be a noetherian locally finite graded algebra with graded Jacobson radical $J$. For a graded $A$-module $M$, let
\[\Gamma_A(M)=\{x\in M\mid x J^n=0 \text{ for some }n\geq 1\}.\]
The right derived functor of $\Gamma_A$ is denoted by $\uR\Gamma_A$. The corresponding functors for graded left $A$-modules are denoted by $\Gamma_{\opp A}$ and $\uR\Gamma_{\opp A}$, respectively.

A graded dualizing complex $\Omega_A$ is called \dfn{balanced} if in $\DbGr{A^e}$,
\[\uR\Gamma_A(\Omega_A) \cong D(A) \cong
\uR\Gamma_{\opp A}(\Omega_A),\]
where $D(-):=\gHom_k(-,k)$ is the Matlis duality functor. 

If $A$ is a noetherian generalized AS Gorenstein algebra of dimension $d$, then $A$ admits a balanced dualizing complex of the form $\Omega_A\cong\omega_A[d]$, where $\omega_A$ is a graded invertible $A$-bimodule \cite[Theorem 7.7]{LW25}.

The following is standard, though we cannot locate a proper reference in this generality. See \cite[Thm 4.16]{YZ99} for the connected graded case. A ring homomorphism $f: A\to B$ is called \dfn{finite} if $B$ is finitely generated as left and right $A$-modules.

\begin{proposition}\label{prop:bdc-quotient}
    Let $f: A\to B$ be a finite homomorphism of noetherian locally finite graded algebras.
    Suppose that $A$ admits a balanced dualizing complex $\Omega_A$.
    Then $B$ admits a balanced dualizing complex $\Omega_B$ such that there are isomorphisms
    \[\Omega_B\cong\RgHom_A(B,\Omega_A)\]
    in the derived category of graded $A$-$B$-bimodules, and 
    \[\Omega_B\cong\RgHom_{\opp A}(B,\Omega_A)\]
    in the derived category of graded $B$-$A$-bimodules.
\end{proposition}

\begin{proof}
    Since $A$ admits a balanced dualizing complex,
    it follows from \cite[Thm 2.21]{LW25}
    that $A$ satisfies $\chi$ on both sides, and $\Gamma_A$ and $\Gamma_{\opp A}$ have finite cohomological dimension.
    By \cite[Thm 8.3(2)]{AZ94}, $B$ satisfies $\chi$ on both sides.
    
    Let $M\in\Gr{B}$ and $N\in\Gr{\opp B}$.
    By the argument in \cite[Lem 4.15]{YZ99}, there are functorial isomorphisms
    \begin{equation}\label{eq:derived-torsion}
    \uR\Gamma_B(M) \cong \uR\Gamma_A(M), \quad
    \uR\Gamma_{\opp B}(N) \cong \uR\Gamma_{\opp A}(N).
    \end{equation}
    Therefore, $\Gamma_B$ and $\Gamma_{\opp B}$ have finite cohomological dimension.
    By \cite[Thm 2.21]{LW25},
    $B$ admits a balanced dualizing complex $\Omega_B$ with
    \[\Omega_B \cong D\uR\Gamma_B(B) \cong D\uR\Gamma_{\opp B}(B).\]
    By \ref{eq:derived-torsion} and local duality \cite[Thm 2.16(2)]{LW25}, there are isomorphisms
    \[\Omega_B\cong D\uR\Gamma_B(B)\cong D\uR\Gamma_A(B)
        \cong \RgHom_A(B,\Omega_A),\]
    and
    \[\Omega_B\cong D\uR\Gamma_{\opp B}(B)\cong D\uR\Gamma_{\opp A}(B)
        \cong \RgHom_{\opp A}(B,\Omega_A).\]
\end{proof}

\section{Prime decomposition of graded algebras}

Let $\cD(A,B)$ be the derived category of graded $A$-$B$ bimodules. An $A$-module is \dfn{perfect} if it has a bounded resolution by finitely generated projective $A$-modules.

\begin{proposition}\label{prop:split-mono}
    Let $f: A\to B$ be a finite homomorphism of noetherian locally finite graded algebras, where $A$  admits a balanced dualizing complex $\Omega_A$. If $B$ is a perfect $A$-module, then the canonical morphism $\Omega_A\to B\Lotimes_A \Omega_A$ induces a split monomorphism
    \[\RgHom_A(B,\Omega_A)\to \RgHom_A(B,B\Lotimes_A \Omega_A)\]
    in $\cD(A,B)$.
\end{proposition}

\begin{proof}
    Consider the adjunction between the derived extension of scalars
    \[B\Lotimes_A \blank: \cD(A,B)\to \cD(B,B)\]
    and the restriction of scalars along $f$. Since $X\defeq\RgHom_A(B,\Omega_A)$ is isomorphic to the restriction of $\Omega_B\in \cD(B,B)$,
    \[\eta_X: X\to B\Lotimes_A X\]
    is a split monomorphism in $\cD(A,B)$, where a left inverse is given by the counit
    \[B\Lotimes_A \Omega_B\to \Omega_B.\]
    Since $B$ is a perfect $A$-module, the natural tensor-evaluation morphism gives an isomorphism
    \[Y\Lotimes_A \RgHom_A(B,\Omega_A)\xrightarrow{\cong} \RgHom_A(B,Y\Lotimes_A \Omega_A)\]
    in $\cD(A,B)$ for every $Y\in \cD(A,A)$.
    Hence we obtain the following commutative diagram in $\cD(A,B)$:
    \begin{equation*}
        \begin{tikzcd}[column sep=large, row sep=large]
            A\Lotimes_A X
                \arrow[r,"f\Lotimes_A \id_X"]
                \arrow[d,"\cong"]
            &
            B\Lotimes_A X
                \arrow[d,"\cong"]\\
            \RgHom_A(B, \Omega_A)
                \arrow[r]
            &
            \RgHom_A(B, B\Lotimes_A \Omega_A)
        \end{tikzcd}
    \end{equation*}
    Since $A\Lotimes_A X\cong X$, $f\Lotimes_A \id_X$ is precisely $\eta_X$. The assertion follows immediately.   
\end{proof}


\begin{corollary}\label{cor:split-mono}
    Let $A$ be a noetherian generalized AS Gorenstein algebra, $I$ be a graded ideal of $A$. Let $I'$ be the unique graded ideal of $A$ such that $\omega_A I'=I\omega_A$, where $\omega_A$ is the balanced dualizing module of $A$. Suppose $A/I$ is a perfect $A$-module. Then the quotient map $A\to A/I'$ induces a split monomorphism
    \[\RgHom_A(A/I,A)\to \RgHom_A(A/I,A/I')\]
    in $\cD(A,A/I)$. Hence, for every $i\geqslant 0$, the induced morphism
    \[\Ext_A^i(A/I,A)\to \Ext_A^i(A/I,A/I')\]
    is a split monomorphism of graded $A$-bimodules.
\end{corollary}

\begin{proof}
    Since $\omega_A$ is a projective left $A$-module, 
    \[A/I\Lotimes_A \Omega_A\cong (A/I\otimes_A \omega_A)[d]\]
    in $\cD(A/I,A)$. According to \cref{prop:split-mono}, the natural morphism $\omega_A\to A/I\otimes_A \omega_A$ induces a split monomorphism
    \[\RgHom_A(A/I,\omega_A)\to\RgHom_A(A/I,A/I\otimes_A \omega_A)\]
    in $\cD(A,A/I)$. For any graded $A$-bimodule $X$, there is a natural morphism 
    \[\omega_A^{-1}\otimes_A\RgHom_A(A/I, X)\cong \RgHom_A(A/I, \omega_A^{-1}\otimes_A X)\]
    in $\cD(A,A/I)$. Note that the functor $F(-):=\omega_A^{-1}\otimes_A(-)\otimes_A \omega_A$ is an auto-equivalence on graded $A$-bimodules. In particular, $F(A)=A$ and $F(I)=I'$. Applying $F$ to the short exact sequence $0\to I\to A\to A/I\to 0$, we obtain that $F(A/I)\cong F(A)/F(I)\cong A/I'$.
    Hence we obtain the following commutative diagram in $\cD(A,A/I)$,
    \begin{equation*}
        \begin{tikzcd}[column sep=large, row sep=large]
            \omega_A^{-1}\otimes_A\RgHom_A(A/I, \omega_A)
                \arrow[r]
                \arrow[d,"\cong"]
            &
            \omega_A^{-1}\otimes_A\RgHom_A(A/I, A/I\otimes \omega_A)
                \arrow[d,"\cong"]\\
            \RgHom_A(A/I, A)
                \arrow[r]
            &
            \RgHom_A(A/I, A/I')
        \end{tikzcd}
    \end{equation*}
    and the assertion follows immediately.
\end{proof}

\begin{corollary}\label{cor:semiprime}
    Let $A$ be a noetherian generalized AS Gorenstein algebra. For a graded nilpotent ideal $I$ of $A$, $\pdim_A(A/I)<\infty$ if and only if $I=0$. In particular, noetherian generalized AS regular algebras are semiprime.
\end{corollary}

\begin{proof}
    It follows from \cref{cor:split-mono} that the quotient map $\pi:A\to A/I'$ induces an injection 
    \[\pi_*:\Hom_A(A/I,A)\to \Hom_A(A/I, A/I').\]
    If $I\neq 0$, then $I'\neq 0$. Since $I$ is nilpotent, there exists a nonnegative integer $m$ such that $I'I^m\neq 0$, $I' I^{m+1}=0$. Choose $0\neq x\in I' I^m$. Then $x\in I'$ such that $xI=0$. However, for \[0\neq f: A/I\to A, \quad \overline{a}\mapsto xa,\]
    $\pi_*(f)=0$, contradiction.
\end{proof}

\begin{remark}
    When restricted to connected graded algebras, \cref{cor:semiprime} provides a new proof of \cite[Theorem 1.2]{CL26}. It is also worth mentioning that, unlike AS regular algebras, there are semiprime AS Gorenstein algebras that are not domains. See the following example. 
\end{remark}

\begin{example}
    In $k[x,y]$, $(x)$ and $(y)$ are prime ideals. Hence $(xy)=(x)\cap (y)$ is a semiprime ideal of $k[x,y]$. It follows that $A\coloneq k[x,y]/(xy)$ is a semiprime ring. By Rees Lemma, $A$ is AS Gorenstein of dimension $1$. Since $x$ is a zero divisor of $A$, $A$ is not a domain.
\end{example}

Next we characterize when a semiprime ring is a direct product of prime rings.

\begin{lemma}\label{lem:min-idem}
    Let $A$ be a noetherian semiprime ring, $\pp$ and $\qq$ be minimal prime ideals of $A$. If the quotient map $\pi: A\to A/\qq$ induces a split monomorphism of $A$-bimodules
    \[\pi_*: \Hom_A(A/\pp, A)\to \Hom_A(A/\pp, A/\qq),\]
    then $\pp=\qq$, and $\pp$ is generated by a central idempotent of $A$.
\end{lemma}

\begin{proof}
    Let $\Min A$ be the set of minimal prime ideals of $A$.  If $0\in\Min A$ then there is nothing to prove. If $0\notin \Min A$, then $\pp \neq 0$, and $\Min A\setminus \{\pp\}\neq \emptyset$ \cite[Lemma 11.40]{Lam99}. Let $I=\Ann_l(\pp)$. By \cite{Lam99}, 
    \[I=\mathop{\cap}\limits_{\substack {\pp'\in \Min A\\ \pp'\neq \pp}}\pp'\neq 0.\]
    Since $\qq$ is a nonzero prime ideal, $\Hom_A(A/\pp, A/\qq)=0$ if $\pp\neq \qq$. Hence the injection
    \[0\neq I\cong \Hom_A(A/\pp, A)\hookrightarrow \Hom_A(A/\pp, A/\qq)\]
    implies that $\pp=\qq$.
    Let $B=A/\pp$. Then $\pi_*$ induces a split monomorphism of $A$-bimodules:
    \[\iota: I\to B, \quad x\mapsto x+\pp.\]
    Therefore there exists an $A$-bimodule morphism $\rho: B\to I$ such that $\rho \circ \iota=\id_I$. Hence $B=\im \iota\oplus \ker\rho$ as $A$-bimodules. Note that the $A$-bimodule structure of $B$ is induced by $\pi: A\to A/\pp=B$. Hence $A$-subbimodules of $B$ are ideals of $B$. In particular, $\im\iota$ and $\ker\rho$ are ideals of $B$ such that $\im\iota\cdot\ker\rho\subseteq \im\iota\cap \ker\rho=0$. Since $B$ is a prime ring and $\im\iota\neq 0$, we conclude that $\ker\rho=0$. In other words, $B=\im\iota$. It follows that $\pi_*$ is an isomorphism. So there exists $f\in \Hom_A(A/\pp, A)$ such that $\pi f=\id_{A/\pp}$. Hence the short exact sequence of $A$-bimodules $0\to \pp \to A\to A/\pp\to 0$ splits, and $\pp$ is generated by a central idempotent of $A$.
\end{proof}

\begin{proposition}\label{prop:idem-proj-per}
    Let $A$ be a noetherian semiprime generalized AS Gorenstein algebra, $\pp$ be a minimal prime ideal of $A$. Then the following are equivalent:
    \begin{enumerate}
        \item $\pp$ is generated by a central idempotent of $A_0$;
        \item $A/\pp$ is a projective $A$-module;
        \item $A/\pp$ is a perfect $A$-module.
    \end{enumerate}
\end{proposition}

\begin{proof}
    By \cite{NV04}, minimal prime ideals of $A$ are graded ideals. Obviously, $(1)\Rightarrow (2)\Rightarrow (3)$. Note that the functor $F(-):=\omega_A^{-1}\otimes_A(-)\otimes_A \omega_A$ permutes minimal prime ideals of $A$. Hence $(3)\Rightarrow (1)$ follows immediately from \cref{cor:split-mono} and \cref{lem:min-idem}.
\end{proof}

\begin{theorem}\label{thm:prime-decomposition}
    Let $A$ be a noetherian generalized AS Gorenstein algebra. Then the following are equivalent:
    \begin{enumerate}
        \item $A$ is a finite direct product of prime graded algebras;
        \item for every minimal prime ideal $\pp$ of $A$, $A/\pp$ is a projective $A$-module;
        \item for every minimal prime ideal $\pp$ of $A$, $A/\pp$ is a perfect $A$-module;
    \end{enumerate}
\end{theorem}

\begin{proof}
    Similarly, it suffices to prove $(3)\Rightarrow (1)$. Let $\pp_1,\dotsc, \pp_t$ be the minimal prime ideals of $A$, and let $N=\cap_{i=1}^t \pp_i$. Then each $\pp_i$ is a graded ideal \cite{NV04}, and $N$ is nilpotent. Moreover, the functor $F(-):=\omega_A^{-1}\otimes_A(-)\otimes_A \omega_A$ permutes $\{\pp_i\}_{i=1}^t$. Let $\qq_i=F(\pp_i)$. By \cref{cor:split-mono}, $\pi: A\to A/\qq_i$ induces an injection
    \[\pi_*: \Hom_A(A/\pp_i, A)\to\Hom_A(A/\pp_i, A/\qq_i).\]
    By direct calculation, $\ker \pi_*\cong \qq_i\cap \Ann_l(\pp_i)$. Since $N\subseteq \qq_i$, it follows that \[N\cap \Ann_l(\pp_i)=0, \quad \forall 1\leqslant i\leqslant t.\]
    Hence, for every nonzero ideal $I$ of $A$ contained in $N$ and $1\leqslant i\leqslant t$, we have $I\pp_i\neq 0$. Suppose $N\neq 0$. By induction we conclude that $N\prod_{i=1}^t \pp_i\neq 0$, and moreover, $N(\prod_{i=1}^t \pp_i)^m\neq 0$ for all $m\geqslant 1$. Hence $N^{m+1}\supseteq N(\prod_{i=1}^t \pp_i)^m\neq 0$ for all $m\geqslant 1$, contradicting the fact that $N$ is nilpotent. Hence $N=0$, and the rest follows from \cref{prop:idem-proj-per}.
\end{proof}

The following result is well-known to experts, see \cite[Proposition 4.6]{RR22} for instance. We give a short proof here for convenience.  

\begin{lemma}\label{lem:pointwise-ASG}
    Let $A=\prod_{i=1}^t A_i$ be a finite direct product of locally finite graded algebras. Then:
    \begin{enumerate}
        \item $A$ is generalized AS Gorenstein of dimension $d$ if and only if each $A_i$ is generalized AS Gorenstein of dimension $d$;
        \item $A$ is generalized AS regular of dimension $d$ if and only if each $A_i$ is generalized AS regular of dimension $d$;
    \end{enumerate}
\end{lemma}

\begin{proof}
    Let $e_i$ be the central idempotent of $A$ corresponding to $A_i$. Let $S=A/J$, and $S_i=A_i/J_i$, where $J$ and $J_i$ are the corresponding graded Jacobson radicals. Then $S\cong \prod_{i=1}^t S_i$. Since $A_i=e_i A$ is a graded projective $A$-module, for any $M\in \Gr {A_i}$, projective resolutions of $M$ over $A_i$ are also projective resolutions of $M$ over $A$. Hence for all $j\geqslant 0$, 
    \[\gExt_A^j(S,A)\cong \bigoplus_{i=1}^t \gExt_A^j(S_i, A)\cong \bigoplus_{i=1}^t \gExt_{A_i}^j(S_i,A_i).\]
    In particular, let $U=\gExt_A^d(S,A)$, then $e_i Ue_j=0$ for $i\neq j$, and $e_i Ue_i\cong \gExt_A^d(S_i, A_i)$. It follows that $U$ is an invertible $S$-bimodule if and only if each $e_i Ue_i$ is an invertible $S_i$-bimodule. The rest follows since $\idim_A(A)=\max\limits_{1\leqslant i\leqslant t}\idim_{A_i}(A_i)$, and $\gldim(A)=\max\limits_{1\leqslant i\leqslant t}\gldim (A_i)$.
\end{proof}

We end this section by the prime decomposition result of generalized AS regular algebras, which follows immediately from \cref{thm:prime-decomposition} and \cref{lem:pointwise-ASG}.

\begin{corollary}\label{cor:prime-decomposition}
    Every noetherian generalized AS regular algebra of dimension $d$ is a finite direct product of prime generalized AS regular algebras of dimension $d$.
\end{corollary}

\section{Semisimple Hopf actions and Auslander theorem}

Throughout let $H$ be a finite dimensional semisimple Hopf algebra over $k$. Then $H$ has a unique normalized (left and right) integral $t$ \cite[Theorem 2.2.1]{Mon93}. That is, 
\[h\rightharpoonup t=\epsilon(h)t =t\leftharpoonup h, \quad \epsilon(t)=1.\]
Suppose that $A$ is an $H$-module algebra. Then $e=1\# t$ is an idempotent of $B=A\# H$, hence $I=BeB$ is an idempotent ideal of $B$. Auslander map is given by
\[\varphi_{A,H}: A\# H\to \End_{A^H}(A),\quad  a\#h \mapsto [b\mapsto a(h\rightharpoonup b)].\]

For an $A$-module $M$, the \dfn{$j$-number} of $M$ is defined as
\[j_A(M)=\min\{i\in \NN\mid \Ext_A^i(M,A)\neq 0\}.\] 
Recall that, $\varphi_{A,H}$ is injective if and only if $j_B(B/I)\geqslant 1$, if and only if $B$ is a prime ring \cite[Lemma 1.16]{Zhu23}; $\varphi_{A,H}$ is bijective if and only if $j_B(B/I)\geqslant 2$ \cite[Proposition 2.9]{Buc03}.

\begin{proposition}\label{prop:primeness-of-smash-product}
    Let $A$ be a noetherian AS regular algebra. Suppose that $H$ acts inner faithfully and homogeneously over $A$. Then $A\# H$ is a prime ring.
\end{proposition}

\begin{proof}
    Since $B=A\# H$ is a finitely generated free module over $A$ on both sides, it is a noetherian locally finite $k$-algebra. Therefore \cite[Theorem 4.1]{RRZ14} and \cite[Theorem 5.15]{RR22} imply that $B$ is generalized AS regular. By \cref{cor:prime-decomposition}, it suffices to prove that $Z(B)\cap B_0=k$.

    Take $1\#h\in Z(B)\cap B_0$. Then $(a\#1)(1\# h)=(1\# h)(a\# 1)$ gives 
    \[a\otimes h=\sum (h_{(1)}\rightharpoonup a)\otimes h_{(2)}, \quad \forall a\in A.\]
    In particular,
    \[h\rightharpoonup (a\otimes 1_H)=\sum (h_{(1)}\rightharpoonup a)\otimes h_{(2)}=a\otimes h,\quad \forall a\in A.\]
    Hence, for every $H$-module $W$, 
    \[h\rightharpoonup (a\otimes w)=a\otimes (h\rightharpoonup w), \quad \forall w\in W.\]
    By induction we conclude that, $h$ acts as $\epsilon(h)$ on every $A^{\otimes n}$, where $n\geqslant 1$. Since $H$ acts inner faithfully over $A$,\cite[Theorem 7]{PQ95} implies that $\oplus_{n\geqslant 1}A^{\otimes n}$ is a faithful $H$-module. Hence $h=\epsilon(h)1_H$, which finishes the proof.
\end{proof}

Note that $A\# H$ being prime is equivalent to $A$ being a faithful $A\# H$-module. Consequently, $A$ is faithful as an $H$-module, which proves a conjecture of Ferraro--Kirkman--Moore--Won\cite[Conjecture 1.6] {FKMW20}.

\begin{corollary}\label{cor:faithful}
    Let $A$ be a noetherian AS regular algebra. If $H$ acts inner faithfully and homogeneously over $A$, then $H$ acts faithfully over $A$.
\end{corollary}

Recall that an $H$-module of dimension $1$ is given by a character $\chi: H\to k$. Let $A_{\chi}=\{a\in A\mid h\rightharpoonup a=\chi(h)a, \ \forall h\in H\}$. Since $A$ is a faithful $H$-module, $A_{\chi}\neq 0$. In fact, it can be verified that after a proper degree-shift, $A_{\hdet^{-1}}$ is exactly the balanced dualizing module of $A^H$.





Next we give a sufficient condition for Auslander map being bijective.

\begin{proposition}\label{prop:Ext}
    Let $A$ be a noetherian generalized AS Gorenstein algebra. Let $I$ be a graded idempotent ideal of $A$ such that $I\omega_A=\omega_A I$, where $\omega_A$ is the balanced dualizing module of $A$. If $A/I$ is a perfect $A$-module, then $\Ext_A^1(A/I,A)=0$.
\end{proposition}

\begin{proof}
    \cref{cor:split-mono} yields an injection $\Ext_A^1(A/I,A)\to \Ext_A^1(A/I, A/I)$. Since $I$ is idempotent, $\Hom_A(I,A/I)=0$. Applying $\Hom_A(-,A/I)$ to the short exact sequence $0\to I\to A\to A/I\to 0$, we obtain $\Ext_A^1(A/I, A/I)=0$ as desired.
\end{proof}


\begin{theorem}\label{thm:Auslander-thm}
    Let $A$ be a noetherian AS regular algebra. Suppose $H$ acts inner faithfully and homogeneously over $A$. If the $H$-action over $A$ has trivial homological determinant, then Auslander map is a bijection.
\end{theorem}

\begin{proof}
    Let $t$ be the normalized integral of $H$. Let $B=A\# H$, and $I=(1\# t)$. By \cite[Theorem 4.1]{RRZ14}, $B$ admits a balanced dualizing complex 
    \[\Omega_B\cong {}_{\mu_B}B_1(-\ell)[d].\]
    Moreover,
    \begin{equation}\label{eq:nakayama}
        \mu_B=\mu_A\# (\Xi_{\hdet_A}^l\circ \mu_H),
    \end{equation}
    where $\Xi_{\hdet_A}^l$ refers to the left winding automorphism of $\hdet_A$. For every $z\in Z(H)$, \cite[Lemma 2.6]{RRZ14} gives that $\mu_H(z)=z$, and \cref{eq:nakayama} implies that $\mu_B(1\# t)=1\# t$. The rest follows from \cref{prop:Ext}. 
\end{proof}

\begin{proposition}\label{prop:trivial-hdet}
    Let $A$ be a noetherian AS Gorenstein algebra of dimension $d$ with parameter $\ell$. Suppose $H$ acts inner faithfully and homogeneously over $A$. Then the following are equivalent:
    \begin{enumerate}
        \item the $H$-action over $A$ has trivial homological determinant;
        \item $A^H$ is AS Gorenstein of dimension $d$ with parameter $\ell$.
    \end{enumerate}
    If moreover $A$ is AS regular then they are also equivalent to:
    \begin{enumerate}
        \item [(3)] $A^H$ is AS Gorenstein, and $\varphi_{A,H}$ is bijective.
    \end{enumerate}
\end{proposition}

\begin{proof}
    (1)$\Rightarrow$ (2): This is \cite[Theorem 3.6]{KKZ09}.
    
    (2)$\Rightarrow$ (1): By \cite[Theorem 2.4]{KZ21} $A_{\hdet^{-1}}=A^H$. Hence for every $a\in A^H$ and $h\in H$, $\hdet_A^{-1}(h)a=h\rightharpoonup a=\epsilon(h)a$. That is, $\hdet_A(h)=\epsilon(h)$ for all $h\in H$.

    Suppose $A$ is AS regular.

    (1)$\Rightarrow$ (3): This is \cite[Theorem 3.6]{KKZ09} and \cref{thm:Auslander-thm}.

    (3)$\Rightarrow$ (1): If $\hdet_A$ is not trivial, then $\End_{A^H}(A)$ has a nonzero component of negative degree \cite[Corollary 2.6]{KZ21}. Since $A\# H$ is $\NN$-graded, $\varphi_{A,H}$ is not an isomorphism.
\end{proof}

\begin{remark}
    The requirement of parameter is necessary. In fact, take 
    \[A=\CC\langle x,y\rangle/(xy+yx),\]
    then $A$ is AS Gorenstein (precisely, AS regular) with parameter $2$. Take $G=\{1,\sigma\}$, where $\sigma: A\to A$, $x\mapsto -x$, $y\mapsto y$. Then $A^G=\CC[x^2,y]$ is a weighted polynomial ring, which is AS Gorenstein with parameter $3$. By direct calculation $\hdet_A(\sigma)=-1$.
\end{remark}

\myprintbibliography

\end{document}